\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Total variation of softmax under coordinatewise logit errors}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\title[Softmax variation under logit errors]{Total variation of softmax under coordinatewise logit errors}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\hypersetup{pdfkeywords={softmax perturbation, total variation, logit quantization, approximation scheme, robust optimization, zonotope}}
\theoremstyle{definition}
\newtheorem*{slateconjecture}{Conjecture}
\newtheorem{slatequestion}{Question}
\begin{document}
\begin{abstract}
For two softmax distributions whose logits may vary in separate
intervals we give a fully polynomial approximation scheme for their
largest total variation distance. It guarantees relative accuracy
even for arbitrarily small distances. With a given base law a
faster additive certificate costs $O(n^2\log n)$ operations and has
a gap quadratic in the largest atom for bounded errors. Both methods
produce realizing perturbations. Even with identical intervals,
deciding equality in the distribution-free bound is NP-complete.
\end{abstract}
\maketitle

\section{A finite-dimensional bound}

Let $p_i>0$ sum to one. Add errors in $[\log a_i,\log b_i]$
to the logits, where $0<a_i\le b_i$. The new probabilities have form
$q_i=p_i s_i/\sum_j p_j s_j$ with $a_i\le s_i\le b_i$. Write
\[
 T=\max_s \tfrac12\|q-p\|_1,\quad A=\sum_i p_i a_i,\quad
 B_i=p_i b_i,\quad d_i=p_i(b_i-a_i).
\]
Bounds using the Hilbert metric \cite{cf} control the change by the
spread of the perturbations. Coordinatewise softmax bounds are also
used in robustness verification \cite{wei}. We keep the given base
probabilities and all the error intervals in a joint optimization.

For $x\in[0,1]^n$ put
\[
 F(x)=\frac{\sum_i B_i x_i}{A+\sum_i d_i x_i}-\sum_i p_i x_i,
 \qquad U=\max_{x\in[0,1]^n}F(x).
\]
\begin{theorem}\label{thm:tv}
One can compute $U$ and a set $S$ in $O(n^2\log(2n))$ real
arithmetic operations and comparisons, allowing square roots, such that
\begin{equation}\label{eq:gap}
 F(\mathbf1_S)\le T\le U\le F(\mathbf1_S)
       +\max_i\frac{p_i d_i}{(\sqrt{A+d_i}+\sqrt A)^2}.
\end{equation}
Taking the upper multiplier on $S$ and the lower one elsewhere
realizes variation at least $F(\mathbf1_S)$. If $a_i\ge a>0$ and
$b_i\le b$, the last error is at most
$(b-a)\|p\|_\infty^2/(4a)$.
\end{theorem}

The quadratic dependence is useful for diffuse distributions.
With $p_i\le10^{-3}$ and all multipliers in $[1/2,2]$ the additive
gap is at most $7.5\cdot10^{-7}$, regardless of the number of tokens.

\section{The optimizing segment}

First,
\begin{equation}\label{eq:binary}
   T=\max_S\max_s\{q(S)-p(S)\}=\max_{x\in\{0,1\}^n} F(x).
\end{equation}
Indeed $q(S)$ increases in each multiplier in $S$ and decreases in
each multiplier outside it. This accounts for the first two inequalities
of \eqref{eq:gap} for any $S$.

\begin{lemma}\label{lem:edge}
Some continuous optimizer can be chosen on a segment with a single
free coordinate. A list of $O(n^2)$ such segments containing an
optimizer can be scanned in $O(n^2\log(2n))$ operations.
\end{lemma}
\begin{proof}
Map the cube onto the zonotope
$Z=\sum_i[0,g_i]$ in $\mathbb R^3$, $g_i=(B_i,d_i,p_i)$.
The objective on $Z$ is $\Phi(B,D,P)=B/(A+D)-P$.
A maximizer cannot be in the relative interior of a face of dimension
at least two, including $Z$ itself. If projection of the tangent space
to $(B,D)$ has a kernel, one can move strictly down in $P$.
Otherwise the face is two-dimensional and $P$ is affine in $B,D$
there. The Hessian determinant of $B/(A+D)$ is $-(A+D)^{-4}$,
so a local maximum in that plane is impossible.

Group parallel generators, adding vectors in each group (all have
positive last coordinate). For the direction of one group take a unit
normal $v$ varying in its perpendicular plane. Except at directions
perpendicular to another group, the exposed face maximizing the scalar
product with $v$ is a segment. Its base is the sum of all
other groups with positive scalar product. Every edge occurs this way,
since a normal exposing its relative interior must be orthogonal
precisely to its parallel generators. This includes the one-dimensional
case by taking the whole segment.

For each group sort the exceptional directions around the circle,
then sweep, updating the base by a vector addition or subtraction
at each crossing, processing ties together. These directions are the
two orientations of cross products with other groups, so comparisons
require only plane orientation and half-plane tests. Along each segment
successively turn on the original generators of the parallel group in
fixed order. This traverses the whole segment with at most one fractional
coordinate. There are $O(n)$ angular intervals per group, hence
$O(n^2)$ individual pieces in all. Store the best interval, group and
piece indices and reconstruct that base once at the end. Sorting costs
$O(n^2\log(2n))$. On each piece the derivative is a constant divided
by a squared affine function, minus a constant, so testing endpoints
and an interior stationary point takes constant time.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tv}]
An integral optimizer gives equality. Otherwise on the piece given
by Lemma~\ref{lem:edge} the function has the form
\[
      h(t)=\frac{C+B_i t}{z+d_i t}-P_0-p_i t,\quad
                    0\le t\le1,\quad z\ge A .
\]
For $d_i=0$ an endpoint suffices. At an interior maximum $t$ we have
$B_i z-C d_i=p_i(z+d_i t)^2$. Substitution gives both rounding costs,
\[
 h(t)-h(0)=\frac{p_i d_i t^2}{z},\qquad
 h(t)-h(1)=\frac{p_i d_i(1-t)^2}{z+d_i}.
\]
The smaller cost is largest as a function of $t$ at the crossing of
the two displayed quadratics. Taking the better endpoint gives cost
at most $p_i d_i/(\sqrt z+\sqrt{z+d_i})^2$.
Use $z\ge A$ and \eqref{eq:binary} to conclude.
\end{proof}

\begin{corollary}\label{cor:refine}
For any index set $J$, solve the relaxation separately on each of the
$2^{|J|}$ faces obtained by fixing $x_J$ to zero-one values. Taking
maxima of the upper and lower bounds gives \eqref{eq:gap} with its
error maximum restricted to $i\notin J$, interpreted as zero if empty.
\end{corollary}
\begin{proof}
The image of each face is a translated zonotope. The argument applies
unchanged with a base denominator at least $A$.
\end{proof}

\section{Identical intervals}

Suppose $a_i=a$, $b_i=b$ and $r=b/a>1$. In this case $F(x)$
depends only on $u=p\cdot x$ and equals
\[
 f(u)=\frac{ru}{1+(r-1)u}-u .
\]
The derivative vanishes only at $u_*=(1+\sqrt r)^{-1}$, giving
$U=(\sqrt r-1)/(\sqrt r+1)$, the sharp Hilbert bound. Accumulating
atoms in any order until crossing $u_*$ and testing the two adjacent
partial sums gives the rounding guarantee in linear time.
For the uniform law on $n$ points the answer is the larger
of $f(\lfloor nu_*\rfloor/n)$ and $f(\lceil nu_*\rceil/n)$.
When $r=9$ and $n\equiv2\pmod4$, the nearest grid points are
$1/(2n)$ away. Taylor expansion at $u_*=1/4$, where
$f''(u_*)=-16/3$, gives $U-T\sim 2/(3n^2)$. Thus the quadratic
order in \eqref{eq:gap} is sharp.

\begin{proposition}\label{proposition1}
For rational probabilities and common multipliers in $[1,9]$ the
decision problem $T=1/2$ is NP-complete.
\end{proposition}
\begin{proof}
By strict concavity and \eqref{eq:binary} the certificate is a subset
of mass $1/4$. Given a PARTITION instance \cite{gj} of positive
weights of sum $W$, append one weight $W$ and normalize by $2W$.
A quarter of the resulting mass must come entirely from the old
weights and sums to $W/2$ before normalization. This gives the
reduction in both directions.
\end{proof}

\section{Relative accuracy for two uncertain softmax vectors}

The additive certificate above works best for diffuse probabilities.
We now obtain a relative guarantee even when the maximum distance is
arbitrarily small. Both sets of logits can be uncertain, with different
intervals and different centres.

For positive lower weights normalized to sum one, write the two
weight boxes as
\[
 [a_i,a_i+d_i],\qquad [b_i,b_i+e_i],
 \qquad \sum a_i=\sum b_i=1,\qquad d_i,e_i\ge0 .
\]
Here each box has been divided by its own lower total. Let $D$ be the
largest total variation distance between their normalized laws.

\begin{theorem}\label{thm:scheme}
For $0<\eta<1$ a deterministic algorithm returns a pair of corners
of distance at least $(1-\eta)D$. It takes $O(n^5/\eta^4)$ arithmetic
operations with indexed arrays, or $O(n^3/\eta^2)$ if one law is
fixed. For rational inputs this is a fully polynomial approximation
scheme. The arithmetic bounds are independent of the logit spread.
\end{theorem}

\begin{proof}
Write $v(t)=t/(1+t)$ and use $a(S)$ for a subset sum. Maximizing
the difference on an event $S$ puts the first weights at their upper
ends on $S$ and the second at their upper ends off $S$, with all
remaining weights at their lower ends. Hence $D$ is the largest value of
\begin{equation}\label{eq:two}
 a(S)-b(S)+v(d(S))a(S^c)+v(e(S^c))b(S).
\end{equation}
Each product is at most $2D$, since the signed first term is at least
$-D$ by choosing both lower endpoints.

First fix membership of every atom of $a$ or $b$ having mass above
$1/2$ in its respective law. This gives at most four branches.
Within a branch consider the first product and let $V,A$ be the
separate maxima of its two factors. We claim
\begin{equation}\label{eq:scales}
                              VA\le 16D .
\end{equation}
Let $I$ be the indices fixed in $S$, $J$ those fixed outside it
and $F$ the free indices. Then $V=v(d(I\cup F))$,
$A=a(J\cup F)$. The set $I$ gives $v(d(I))A\le2D$.
If an $a$-atom larger than $1/2$ lies in $J$, take $S=I\cup F$
to get $VA\le4D$. If it lies in $I$, use $S=F$ in the
\emph{unrestricted} problem. Its complement has mass above $1/2$,
so $v(d(F))\le4D$. Subadditivity of $v$ gives $VA\le6D$.
In the absence of a large atom, split the alphabet at the first
partial mass reaching $1/4$. Both parts have mass at most $3/4$,
so $v$ of the increment sum on each is at most $8D$. Subadditivity
again proves \eqref{eq:scales}. The second product has the same
bound with its own separate maxima, by exchanging laws and
complementing the event.

Process the free indices one by one starting with the forced choices.
For an assignment of processed indices to two sets $S_1,S_0$ keep
the four coordinates
\[
 v(d(S_1)),\quad a(S_0),\quad v(e(S_0)),\quad b(S_1)
\]
and the signed score $a(S_1)-b(S_1)$. Divide each coordinate range
from zero to its branch maximum into $M=\lceil64n/\eta\rceil$ equal
bins, including the right endpoint in the last bin. Omit a product
with zero maximum. Try both assignments of the next index, then in
each occupied cell retain a representative of largest signed score.
Every retained state records unrounded sums and a predecessor.

Follow a maximizing assignment. At each step extend its current
representative by the same decision as the assignment, then take the
survivor of that cell. Its signed score never falls below the target
partial score. The coordinate differences in units of their respective
maxima grow by at most $1/M$ per step. Indeed ordinary additions
preserve differences, and adding $c\ge0$ to a sum before applying $v$
cannot increase the difference since
\[
 |v(x+c)-v(y+c)|=\frac{|x-y|}{(1+x+c)(1+y+c)} .
\]
Each product therefore loses at most $2nVA/M$. By \eqref{eq:scales}
the two losses total at most $\eta D$. Return the corners given by
the best surviving event over the branches. Their distance is at
least the signed difference on that event.

There are $M^4$ cells per stage, or $M^2$ if one box is fixed. Bin
indices use integer division, and no sum is rounded in stored data.
All sums of input rationals have polynomial bit length, as do the
scores and bin comparisons. This proves both complexity assertions.
\end{proof}

The state pruning is in the tradition of approximation schemes for
dynamic programs \cite{woeg}. The estimate \eqref{eq:scales} is what
allows additive grids to give relative accuracy despite cancellation.
A returned distance $d_*$ gives a two-sided interval
$[d_*,\min(1,d_* /(1-\eta))]$. With one box fixed at the initial
law this applies directly to the NP-complete equality problem above.

\section{A fixed readout}

For a unit-diameter list of vectors $v_i$ the movement of
$\sum_i q_i v_i$ is bounded by $T$. Indeed the positive and negative
parts of $q-p$ have equal mass, and after normalization give two
convex combinations of the list. This uniform bound is sharp over
lists, as seen by taking scalar indicators of the maximizing set.
A fixed scalar readout allows a faster calculation.

\begin{proposition}\label{prop:readout}
For specified real $v_i$, the largest possible $\sum_i q_i v_i$ is
the unique zero of the decreasing piecewise affine function
\[
 G(t)=\sum_i p_i\{b_i(v_i-t)_+-a_i(t-v_i)_+\}.
\]
Both extreme readouts take $O(n\log(2n))$ operations. The formula
also applies to the projection of a vector readout on any fixed
linear functional.
\end{proposition}
\begin{proof}
The function is the maximum of $\sum_i p_i s_i(v_i-t)$ over the box.
Its slope is at most $-A$ between knots. Its sign tests whether the
maximum normalized average exceeds $t$. Sort the $v_i$ and scan the
knots, updating slope and intercept when a multiplier changes from
$b_i$ to $a_i$. Negating the readout gives the other extreme.
\end{proof}

\section*{Local statistics of the variation bound}
For $[a_i,b_i]=[1,9]$, the continuous optimum $U=1/2$ singles
out sets of mass $1/4$ in \eqref{eq:binary}. The distances from
this mass govern the loss in \eqref{eq:gap}. In the local random
energy problem for number partitioning, a deterministic normalization
can fail already at moderately growing energies (Borgs, Chayes,
Mertens and Nair, arXiv:cond-mat/0508600). Here the displacement
from half the total is extensive. We propose to normalize by the
density predicted by exponential tilting of the observed weights.

Let $W_i$ be independent uniform variables on $[1,2]$, $L=\sum_iW_i$
and $p_i=W_i/L$. Choose $\theta$ by
$\sum_i W_i h_i=L/4$, where $h_i=(1+e^{-\theta W_i})^{-1}$, and put
\[
 D_n=\frac{e^{-\theta L/4}\prod_i(1+e^{\theta W_i})}
 {\sqrt{2\pi\sum_i W_i^2 h_i(1-h_i)}} .
\]
\begin{slateconjecture}
The point process
$\sum_{S\subseteq[n]}\delta_{D_n(\sum_{i\in S} W_i-L/4)}$
converges in law to a homogeneous Poisson process of intensity one
on $\mathbb R$. In particular, for the common interval $[1,9]$,
$2LD_n\sqrt{3(U-T)/8}$ converges to a mean-one exponential law.
\end{slateconjecture}

\begin{slatequestion}
Keep these $p_i$, fix $a_i=1$ and take $b_i=9+\sigma_n Z_i$ with
independent uniform $Z_i$ on $[-1,1]$ independent of the weights.
As $\sigma_n$ decreases from $1$ to $0$, what are the transition
scales and limiting laws of $U-T$? When do the few coordinates
near a supporting plane in Lemma~\ref{lem:edge} cease to control
the loss to the best vertex?
\end{slatequestion}

\begin{slatequestion}
For $p_i=1/n$, $[a_i,b_i]=[1,9]$ and independent
$v_i\sim N(0,I_d)$ with $d/n\to\gamma\in(0,\infty)$, what
variational formula gives the almost sure limit of
$\max_s\|\sum_i(q_i-p_i)v_i\|_2$? Here the direction in
Proposition~\ref{prop:readout} can be chosen after seeing the vectors.
\end{slatequestion}

\end{document}